\documentclass[11pt]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\card}{card}
\title{Counterexamples to the Combettes--D\~{u}ng conjecture on polynomial sublevel counts}
\author{Requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We disprove the power--log comparison in Conjecture 4.2 of the 2014
arXiv version of Combettes and D\~{u}ng. A positive coercive integer
polynomial in nine variables has lattice sublevel count of logarithmic
growth exponent \(1/2\), but the count is not comparable to any power
times any power of the logarithm. A two-variable real polynomial gives
a second counterexample, with distinct lower and upper growth exponents.
The corresponding Fourier ellipsoids have no power--log asymptotic
comparison for their Kolmogorov widths.
\end{abstract}

For a polynomial \(P\) put \(N_P(t)=\card\{k\in\Z^d:|P(k)|\le t\}\).
Conjecture 4.2 of \cite{CD}, equation (4.33), posits a power--log comparison
when all the sublevel sets are finite. Our examples even rule out real
exponents in place of the prescribed rational and integral exponents.
They do not contradict the non-degeneracy theorem in \cite{CD}.

\begin{theorem}\label{integral}
There is a positive, coercive polynomial \(P\in\Z[a,b,y,u,v,c_1,c_2,c_3,c_4]\)
of degree 28 such that \(\log N_P(t)/\log t\to1/2\).
Moreover \(\limsup N_P(t)/\sqrt t>0\), but along a sequence \(t_j\to\infty\)
one has \(N_P(t_j)(\log t_j)^L/\sqrt{t_j}\to0\) for every \(L\in\R\).
\end{theorem}
\begin{proof}
Set \(\xi=(a,b,y,u,v,c_1,c_2,c_3,c_4)\), \(c=(c_1,\ldots,c_4)\), and define
\begin{align*}
 D(\xi)&=(y^2-ab(a^2-25b^2))^2 + (au+bv-1)^2+
                  (|c|^2-a^2-b^2)^2,\\
 P(\xi)&=1+|\xi|^2+(a^2+b^2+u^2+v^2)^2+(1+|\xi|^2)^{10}D(\xi).
\end{align*}
The degrees and positivity are immediate, and \(P\ge1+|\xi|^2\). The polynomial is even under $\xi\mapsto-\xi$ and is a sum of squares of integer-coefficient polynomials: the multiplier of $D$ is the square of $(1+|\xi|^2)^5$, and all remaining terms are already squares or sums of squares.
Write \(t=B^4\). Where \(D\neq0\), its integer value is at least one,
so this part contributes \(O(B^{9/5})\).

The elliptic curve \(E:Y^2=X^3-25X\) has rank one. For clarity, the
2-isogeny descent formula gives
\(2^{2+\mathrm{rank}\,E(\Q)}=|\alpha(E)|\,|\alpha(E')|\), where
\(E':Y^2=X^3+100X\) and \(\alpha\) is the square class of the
\(X\)-coordinate, with \(0\) assigned the square class of the linear
coefficient. The usual valuation check outside that coefficient
bounds the two images by \(\{1,-1,5,-5\}\) and \(\{1,2,5,10\}\),
respectively; on \(E'\) nonzero \(X\) is positive. The point \((5,25)\)
on \(E'\) gives class \(5\). Class \(2\) would give coprime \(m,e\)
and \(n^2=2m^4+50e^4\). Reducing modulo 5 gives \(5\mid m,n\);
dividing by 25 then gives \(5\mid e\), impossible. Thus \(|\alpha(E')|=2\)
and the rank is at most one. On \(E\), \(2(-4,6)\) has horizontal
coordinate \(1681/144\), so \((-4,6)\) is non-torsion by Nagell--Lutz.
We use the standard descent, height and torsion results as in \cite[Chapters VIII and X]{Sil}.

If \(D=0\), then \((a,b)\) is primitive. For \(b\ne0\) the point
\((a/b,y/b^2)\) is on \(E(\Q)\); conversely for each rational point
with primitive horizontal coordinates \([a:b]\), \(b^2Y\) is
an integer, since its square is an integer. For \(b=0\) one has
\(a=\pm1,y=0\), giving \(O(B)\) points. Write \(H=\max(|a|,|b|)\).
For a lift \(G\) of a free generator, the heights of \(nG+T\), with
\(T\) torsion, satisfy
\[
 \log H=A n^2+O(1), \qquad A=2\widehat h(G)>0,
\]
with a uniform bounded error. Every \(|n|\) contributes at most a
bounded number of triples \((a,b,y)\), counting the choices of sign.

The primitive condition implies \(4\nmid a^2+b^2\). Jacobi's
four-square identity therefore gives
\[
 8H^2\le r_4(a^2+b^2)\le 8(a^2+b^2)(1+\log(a^2+b^2)).
\]
The B\'ezout solutions form a translate of the integer multiples
of \((b,-a)\), so at most \(1+2B/H\) solutions can have both
coordinates bounded by \(B\). Thus for \(H\le B\) the count per
triple is \(O(BH\log(2H))\). Conversely a solution has
\(|u|,|v|\le2H\); one obtains it by first choosing \(u\) modulo
\(|b|\) (the case \(b=0\) is immediate). If \(B\ge8H\), adding
\(j(b,-a)\) for \(|j|\le B/(4H)\) keeps \(|u|,|v|\le B/2\).
All these choices and all four-square representations are admitted:
\[
 P\le1+4H^2+B^2/2+26H^4+(2H^2+B^2/2)^2\le B^4 .
\]
The last inequality follows by substituting \(H\le B/8\) and \(B\ge8\).
Consequently the count per triple is at least a constant times \(BH\)
in this range.

With \(x=\log B\), the number of eligible triples is \(O(\sqrt{x})\),
so \(N_P(B^4)\ll B^2(1+x)^{3/2}\). For arbitrarily large \(H\)
choose \(B=8H\) to get \(N_P(B^4)\gg B^2\). More generally, let
\(C_0\) bound the error in \(\log H\) and for each large \(B\)
choose \(n=\lfloor\sqrt{(x-C_0-\log 8)/A}\rfloor\).
Then \(H\le B/8\) and \(\log H\ge x-2\sqrt{Ax}-O(1)\).
These inequalities give the ordinary logarithmic growth exponent.
For the low subsequence set \(x_j=A(j+1)^2-C_0-1\), \(B_j=e^{x_j}\).
An eligible triple then has \(|n|\le j\), so
\[
 \frac{N_P(B_j^4)}{B_j^2}
 \ll B_j^{-1/5}+(1+x_j)^{3/2}e^{-2Aj}.
\]
This tends to zero faster than every negative power of \(\log B_j\).
In fact the same upper and lower estimates give
\[
 \liminf_{t\to\infty}\frac{\log(N_P(t)/\sqrt t)}{\sqrt{\log t}}=-\sqrt A,
 \qquad
 \limsup_{t\to\infty}\frac{\log(N_P(t)/\sqrt t)}{\sqrt{\log t}}=0.
\]
The claimed counterexample follows, since any power--log comparison
would have power \(1/2\).
\end{proof}

\begin{theorem}\label{real}
For \(m\ge3\) and irrational \(\lambda\), set
\(P_\lambda(x,y)=1+x^2+y^2+(x^2+y^2)^m(x-\lambda y)^2\).
If \(\mu\) is the irrationality exponent of \(\lambda\), then the lower
and upper limits of \(\log N_{P_\lambda}(t)/\log t\) are, respectively,
\[
 \frac{1}{m+1},\qquad
 \max\left\{\frac{1}{m+1},\frac12(1-m/\mu)\right\}.
\]
Here \(m/\infty=0\). In particular a Liouville number with \(m=3\)
gives exponents \(1/4\) and \(1/2\).
\end{theorem}
\begin{proof}
Put \(t=B^2\). A disk of radius \(cB^{1/(m+1)}\), for a suitably
small \(c>0\), is admitted. In an annulus with radii \(S,2S\), any
admitted point obeys \(|x-\lambda y|\le B S^{-m}\). Since there
are \(O(S)\) integers \(y\), its count is \(O(S+BS^{1-m})\).
Summing annuli from the inner disk to a radius \(O(B^{2/(m+1)})\)
gives \(O(B^{2/(m+1)})\).

For the lower exponent take a continued-fraction denominator \(q\),
\(B=q^{(m+1)/(m-1)}\), and \(R=B^{2/(m+1)}\).
Outside radius \(R\) we have \(|x-\lambda y|\le1/q\) and \(|y|\le B\).
In a block of \(q\) consecutive integers \(y\) the residues
\(\lambda y\bmod 1\) are \(1/(2q)\)-separated by the best-approximation
property of consecutive convergents. Thus there are only
\(O(1+B/q)=O(R)\) such points, giving the matching upper bound along
this subsequence.

For the upper exponent, in an annulus with \(S\ge4B^{2/(m+1)}\)
the determinant of two admitted points is at most \(4BS^{1-m}<1\),
hence zero. All admitted points there are multiples \(k(p,q)\) of
one primitive vector, with \(q\ge1\) after reversing sign. We have
\(|k|\le B/q\). For finite \(\mu\) and \(\nu>\mu\),
\(|p-\lambda q|\gg q^{1-\nu}\) gives
\(|k|^{m+1}\ll Bq^{\nu-1-m}\).
If \(\nu\le m+1\) this gives \(O(B^{1/(m+1)})\) multiples;
otherwise splitting at \(q=B^{m/\nu}\) gives \(O(B^{1-m/\nu})\).
There are only \(O(\log B)\) annuli; let \(\nu\downarrow\mu\).
For \(\mu=\infty\), the estimate \(|k|\le B/q\) suffices.

For the reverse bound if \(\mu>m+1\), take \(m+1<\nu<\mu\) and
infinitely many convergents with \(|p/q-\lambda|<q^{-\nu}\).
Set \(B=q^{\nu/m}\). For \(1\le k\le cB/q\) the Euclidean size of
\(k(p,q)\) is \(O_\lambda(cB)\), and the nonquadratic term is
\(O_{\lambda,m}(c^{2m+2}B^2)\). A fixed small \(c\) admits all these
points. Let \(\nu\uparrow\mu\). If \(\mu\le m+1\), the disk bound
already suffices. The decimal series \(\sum_{j\ge1}10^{-j!}\) gives
an explicit Liouville example. One variable cannot give this
obstruction: a nonconstant polynomial of degree \(s\) has sublevel
count comparable to \(t^{1/s}\).
\end{proof}

\paragraph{Widths.}
The Fourier ellipsoid in \(L^2(\mathbb T^d)\) with unit constraint
\(\sum_k |P(k)|^2|\widehat f(k)|^2\le1\) has widths
\(d_n=1/\lambda_{n+1}\), where \(\lambda_j\) lists the values \(P(k)\)
with multiplicity in increasing order. Projection onto the first
\(n\) modes gives the upper bound. A unit vector in the first
\(n+1\) modes orthogonal to any proposed \(n\)-dimensional space
gives the lower bound after scaling. A power--log comparison for
\(\lambda_n\) with positive power, by monotone inversion, would
give one for \(N_P(t)\). The examples therefore disprove the analogous
width comparison as well.

\noindent AI tools used: ChatGPT
\end{document}